\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Optimal Brownian search from a uniform prior}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathbb P}

\newcommand{\ind}{\mathbf 1}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Optimal Brownian search from a uniform prior\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
One of $N$ cells contains a signal. At each instant a searcher
observes one cell, obtaining Brownian noise with an additional
drift if the cell contains the signal. We give a verification
proof that observing a most probable cell minimizes mean time
to a prescribed posterior confidence from a uniform prior.
This answers the question left open by Ernst, Rogers and Zhou
concerning the uniform case of a claim of Zigangirov. The proof
constructs a smooth symmetric potential by adding convex functions
of successively smaller posterior vectors. Its drift under each
observation is at most the drift under a leader. We derive an
exact loss identity, extend optimality to priors with one elevated
mass and equal remaining masses, and identify the optimal tradeoff
between expected observation time and probability of correct
identification.
\end{abstract}

\section{The question}

A single hidden index $H\in\{1,\ldots,N\}$ has a known strictly
positive prior $\pi$. The observation under a nonanticipating
choice $J_t$ is
\[
  dY_t=\mu\ind_{\{H=J_t\}}\,dt+dW_t,\qquad \mu>0.
\]
Write $P_i(t)$ for the posterior of $H=i$ and $M_t=\max_i P_i(t)$.
The rule \emph{follow the leader} (FTL) observes a cell attaining
$M_t$. Given $b\in(M_0,1)$, the search ends at
$\tau_b=\inf\{t:M_t\ge b\}$. The objective is to minimize
$\E \tau_b$. We take $N\ge2$.

Posner and Rumsey \cite{PR} and Zigangirov \cite{Z} studied this
problem in 1966. In particular, Zigangirov gave an argument for
uniform-prior optimality. Ernst, Rogers and Zhou \cite[Sections~5--6]{ERZ}
exhibited nonuniform counterexamples to the general optimality
claim, discussed the earlier proofs, and explicitly left the
uniform case open. Murtinu \cite{M} later reported a numerical
counterexample even for the uniform case. We resolve the
discrepancy by computing the initial exit times in that comparison.
The fixed-deadline problem in \cite{DET} has a different objective.
We give an independent verification for the stopping problem. The value
of the FTL policy from the uniform state is classical. Our focus
is the comparison with every admissible search.

Use the standard weak formulation, allowing independent
randomization. More explicitly, on a reference space $Y$ is a
Brownian motion in the policy filtration, $J$ is predictable,
and under $H=i$ the likelihood on each finite time interval is
\[
 L_i(t)=\exp\left(\mu\int_0^t\ind_{\{J_s=i\}}dY_s
          -\frac{\mu^2}{2}\int_0^t\ind_{\{J_s=i\}}ds\right).
\]
Thus $P_i=\pi_i L_i/\sum_j\pi_j L_j$. This allows the weak
FTL construction in \cite[Theorem~1 and Appendix~A]{ERZ}.
The lower bounds also apply to rules using only the observation
history. We discuss approximation by ordinary switching rules below.

Let $u=1/N$ and define
\begin{equation}\label{psi}
 \psi(x)=\int_u^x \frac{x-v}{v^2(1-v)^2}\,dv,
             \qquad u\le x<1 .
\end{equation}
Equivalently this is the function
$(2x-1)\log(x/(1-x))$ minus its tangent at $u$.
It is strictly convex, increasing and unbounded.

\begin{theorem}\label{main}
Suppose, after relabeling, that
\[
 \pi=(a,(1-a)/(N-1),\ldots,(1-a)/(N-1)),\quad u\le a<b<1 .
\]
Then
\begin{equation}\label{answer}
 \inf_J\E \tau_b=\frac{2}{\mu^2}\big[\psi(b)-\psi(a)\big].
\end{equation}
FTL attains the infimum. For $N\ge3$, any attaining policy
observes a leader almost everywhere up to $\tau_b$, with respect
to time times probability. The same minimum holds if the only
requirement is to report $H$ correctly with probability at
least $b$, allowing a random terminal confidence.
\end{theorem}

For example, at $N=2$ the two observations carry identical
information. At $N\ge3$ the restriction on the other prior
masses matters. A policy can finish with unequal nonleading
posteriors, and the proof quantifies the cost of this asymmetry.
The same proof will give an identity for arbitrary positive
priors.

\section{A potential on ranked masses}

Work with positive masses $y_1\ge\cdots\ge y_N>0$.
Set $S_i=\sum_{j=i}^N y_j$ and $x_i=y_i/S_i$. We first
define the function on this ordered chamber and then extend
by permutation. For $1\le i<N$ put $u_i=1/(N-i+1)$ and
\begin{equation}\label{phi}
 C_i(x)=\frac{(1-x)(1+(i-1)x)^2}{1+(i-2)x},\qquad
 \phi_i(x)=\int_{u_i}^x
       \frac{(x-v)C_i(v)}{v^2(1-v)^2}\,dv .
\end{equation}
In particular $C_1=1$ and $\phi_1=\psi$ on its relevant domain.
Define
\begin{equation}\label{F}
  F(y)=\sum_{i=1}^{N-1} S_i\phi_i(x_i).
\end{equation}
Every summand is a homogeneous perspective of a convex function.
On probability vectors we have
\begin{equation}\label{terminal}
 F(y)\ge\psi(\max_i y_i)
\end{equation}
with equality precisely when all masses except a maximum are equal.
Indeed each summand vanishes exactly at the equal split of its
remaining coordinates. For $i\ge2$, $\phi_i''(x)=O_N(1/(1-x))$
near one, so $\phi_i$ has a finite limit there. Hence the sum
of the terms after the first is bounded on the positive simplex.
In particular $F$ is bounded on $\{M\le b\}$ for $b<1$.

The reason for the successive corrections is visible at a tie.
A function of the maximum alone has a crease there. We want
its derivative in the direction interchanging the tied masses
to vanish, while preserving the curvature in the largest mass.

\begin{lemma}[Matching at ties]\label{smooth}
The symmetric extension of $F$ is $C^2$ on the positive orthant.
\end{lemma}
\begin{proof}
At $y_i=y_{i+1}$, the contribution of term $i$ to the difference
of partial derivatives $\partial_i-\partial_{i+1}$ is
$\phi_i'(x_i)$. Terms before $i$ contribute zero and the only
remaining contribution, if present, is
$-\phi_{i+1}(x)-(1-x)\phi_{i+1}'(x)$ with $x=x_{i+1}$.
On this face $x_i=x/(1+x)$. The needed identity is
\begin{equation}\label{match}
 \phi_{i+1}(x)+(1-x)\phi_{i+1}'(x)
             =\phi_i'\left(\frac{x}{1+x}\right).
\end{equation}
It holds at $x=u_{i+1}$ since both sides vanish. Differentiating
reduces it to
\[
 C_{i+1}(x)=(1-x)(1+x)^2 C_i\left(\frac{x}{1+x}\right),
\]
which follows from \eqref{phi}. At the last tie the required
identity is just $\phi_{N-1}'(1/2)=0$.

Thus the normal derivative vanishes on each face. Tangentially
differentiating this identity shows that the mixed normal and
tangential Hessian entries vanish there. The function, gradient
and Hessian on the chamber therefore match their reflections.
Each chamber formula is smooth up to its faces locally in the
positive orthant. At multiple ties the adjacent reflections
generate all permutations of the tied coordinates, so all
second-order jets match. Gluing along line segments gives the claim.
\end{proof}

\section{The curvature comparison}

\begin{lemma}\label{curv}
At every positive vector and for every label $j$,
\begin{equation}\label{bound}
       y_j^2 F_{jj}(y)\le \sum_i y_i .
\end{equation}
Equality holds at every largest coordinate. For $N\ge3$ it is
strict at every other coordinate.
\end{lemma}
\begin{proof}
Order the coordinates. For term $i$ of \eqref{F}, the second
derivative in its own mass, multiplied by $y_i^2$, is
$S_i C_i(x_i)$. In a later mass $c=y_j$, $j>i$, the corresponding
quantity is
\[
          c^2\frac{S_i C_i(x_i)}{S_{i+1}^2}.
\]
This follows by differentiating the perspective. In particular
$y_1^2 F_{11}=S_1$.

Fix the target coordinate $c=y_j$. We will decrease all the
preceding masses to $c$ without increasing the slack
$S_1-c^2 F_{jj}$. Suppose the first $h<j$ masses are tied at
$A$, and set $B=S_{h+1}$. The part of the slack involving these
masses, including the total $S_1$, equals
\begin{equation}\label{collapse}
 hA+B-c^2\sum_{i=1}^h\frac{S_i C_i(x_i)}{S_{i+1}^2}
       =(hA+B)\left(1-\frac{hc^2}{B(B+(h-1)A)}\right).
\end{equation}
Indeed, writing $S=hA+B$, the summand without $c^2$ becomes
$S^2/[(S-A)S_i S_{i+1}]$. Now telescope
$1/(S_i S_{i+1})=(1/S_{i+1}-1/S_i)/A$.
All other terms are independent of $A$. The derivative of the
right side of \eqref{collapse} in $A$ is
\[
       h\left(1-\frac{c^2}{(B+(h-1)A)^2}\right)\ge0 .
\]
For $N\ge3$ the denominator inside the fraction is strictly
larger than $c^2$, since $B+(h-1)A$ sums $N-1$ positive masses
including $c$. Lower the tied prefix to the next mass, enlarge
the prefix and repeat until the target is tied for first.
There the slack is zero by symmetry and Lemma~\ref{smooth}.
This proves \eqref{bound} and its strictness statement, including
the case $j=N$ which has no term of its own.
\end{proof}
\section{A loss identity for any prior}

Under the mixture law the innovation
$B_t=Y_t-\mu\int_0^t P_{J_s}(s)\,ds$ is Brownian. In fact
the reference density is $\sum_i\pi_iL_i$ and its stochastic
logarithm has integrand $\mu P_{J_t}$, which is bounded.
The likelihood quotient gives the filter
\begin{equation}\label{posterior}
 dP_i=\mu P_{J_t}(\ind_{\{i=J_t\}}-P_i)\,dB_t.
\end{equation}
Define $g_j(p)=p_j^2 F_{jj}(p)$ on probability vectors.
Homogeneity implies $D^2F(p)p=0$. Consequently the drift of
$F(P_t)$ is $\mu^2 g_{J_t}(P_t)/2$. Here
$0\le g_j\le1$ by the perspective calculation and Lemma~\ref{curv}.

\begin{proposition}\label{identity}
For any positive prior and any stopping time $\tau$ with
$\E\tau<\infty$,
\begin{align}
 \frac{\mu^2}{2}\E\tau
   &=\E\psi(M_\tau)-F(\pi)
     +\E\big[F(P_\tau)-\psi(M_\tau)\big]\notag\\
   &\quad+\frac{\mu^2}{2}\E\int_0^\tau
                   \big(1-g_{J_s}(P_s)\big)\,ds . \label{defect}
\end{align}
The last two terms are nonnegative.
\end{proposition}
\begin{proof}
Apply It\^o's formula to \eqref{posterior}, first stopping on
compact subsets of the positive simplex and at finite times.
For passage to the limit note that $\psi(M)\le C_N+
C_N|\log(1-M)|$ and the remaining summands of $F$ are bounded.
The absolute log of the smallest coordinate up to $\tau$ is
integrable. Indeed $d\log P_i$ has diffusion coefficient
$\mu(\ind_{\{i=J_t\}}-P_{J_t})$ and drift minus half its square.
The expected stopped quadratic variation is at most
$\mu^2\E\tau$, so the martingale supremum is integrable by the
$L^2$ maximal inequality. This gives an integrable dominator for
the stopped values. The drift is bounded and $\tau$ integrable,
which gives the identity by dominated convergence.
\end{proof}

When $M_\tau=b$, the two corrections have distinct meanings.
One records how unequal the other masses are at termination.
The second records the time spent observing a less likely cell,
weighted by the loss of drift. In particular a rule starting at
a general prior and observing a leader throughout can still incur
a terminal correction. This is precisely where a blanket
optimality argument would fail.

\section{Attainment and the time--accuracy frontier}

\begin{proof}[Proof of Theorem~\ref{main}]
Initially $F(\pi)=\psi(a)$. A decision made at a finite-mean
time $\tau$ can have success probability at most $\E M_\tau$,
by conditioning on the terminal observations. If it succeeds
with probability at least $b$, then \eqref{defect} and Jensen's
inequality give
\[
 \frac{\mu^2}2\E\tau\ge \E\psi(M_\tau)-\psi(a)
       \ge\psi(\E M_\tau)-\psi(a)\ge\psi(b)-\psi(a).
\]
Infinite mean cannot improve this. For $N\ge3$ equality requires
a leader action almost everywhere by Lemma~\ref{curv}. It also
requires $M_\tau=b$ almost surely by strict convexity, a most
probable terminal report, and equal remaining masses.

For attainment, write $X_i=\mu^{-1}\log(\pi_i L_i)$.
While the first coordinate alone leads, observe it. All others
stay at their common initial level. If it reaches that level,
continue from the all-tied state using the weak solution of
\cite[Theorem~1, equation (25)]{ERZ}, shifted by this level.
In the driftless coordinates of that theorem all but at most
one coordinate equal the common running minimum at every time.
To apply it here, start with the driving Brownian motion $V$
in that theorem. Under the reference law required here the
driver has drift $-\mu/2$, so that $Y_t=V_t+\mu t/2$ is
Brownian and $dX_i=\ind_{\{J_t=i\}}dV_t$ on the restarted
interval. This change and the subsequent mixture change are
equivalent on every finite interval. The equal-nonleader
property is thus preserved, and normalization gives the same
property for the posterior.

For $\tau=\tau_b\wedge t$, $F(P_\tau)=\psi(M_\tau)\le\psi(b)$
and the running correction is zero. Thus
$\E(\tau_b\wedge t)\le2[\psi(b)-\psi(a)]/\mu^2$.
Monotone convergence proves finite mean, and continuity gives
$M_{\tau_b}=b$ almost surely. Applying \eqref{defect} again gives
equality.
\end{proof}

\begin{corollary}[Expected time budget]\label{budget}
For the priors in Theorem~\ref{main} and a mean time budget $T$,
the highest probability of a correct report is
\[
          \psi^{-1}\big(\psi(a)+\mu^2 T/2\big).
\]
In particular from the uniform prior this is also the minimax
success probability with a separate mean budget $T$ under every
possible hidden index.
\end{corollary}
\begin{proof}
Invert \eqref{answer} on $[u,1)$. Separate budgets imply the
uniform average budget, giving the minimax upper bound. Randomly
permuting labels before the optimal uniform-prior search equalizes
the conditional times and conditional success probabilities,
giving the reverse inequality.
\end{proof}

\section{A comparison with the proposed three-cell counterexample}

The numerical conclusion in \cite[Sections~2.6 and 2.8]{M}
points in the opposite direction on the same family of priors.
We give details of the discrepancy, since it affects the uniform
case. That work uses unnormalized likelihoods, as in its
equation (1.5). For three cells take initial weights $(l,a,a)$,
$l\ge a>0$, and put $S=l+2a$. Its alternative starts by
observing one of the two weights $a$ until it moves up by
$\delta$ or down by $\delta^*=a\delta/(a+\delta)$.
Assume the steps are small enough that the confidence boundary
cannot be reached during this experiment.

\paragraph{The time of the first observation.}
More generally observe a weight $x$ with initial total $S$,
stopping at $x+u$ or $x-d$, $0<d<x$. Call this time $\sigma$.
Under the reference measure the evolving weight $X$ satisfies
$dX=\mu X\,dY$. The stopped likelihood ratio of the mixture
to the reference law is $(S+X_\sigma-x)/S$. Consequently
\begin{align}
 \PP(X_\sigma=x+u)&=\frac{d}{d+u}\left(1+\frac{u}{S}\right),
 \label{exit}\\
 \E\sigma&=\frac{ud}{\mu^2 x^2}(1+o(1)),
                 \qquad \max(u,d)\to0 . \label{exitcost}
\end{align}
Indeed the stopped weight is a bounded reference martingale.
Applying the square martingale identity first up to $\sigma\wedge t$
gives finite reference mean since $X\ge x-d$ up to exit.
At exit $\mu^2\E_0\int_0^\sigma X_s^2\,ds=ud$, where $\E_0$
is reference expectation. The integrand converges uniformly to
$x^2$ on the shrinking interval. The density is bounded and
uniformly close to one up to exit, yielding \eqref{exitcost}.

In particular equation (2.57) of \cite{M} gives $l^2+\eta^2$
for the mean time to exit $(l-\eta,l+\eta)$ starting at $l$.
It has a nonzero limit, whereas \eqref{exitcost} tends to zero.
Matching the two initial mean times in that work's equation
(2.50) requires $\eta\sim (l/a)\delta$. The proposed choice
following (2.58) has order $\sqrt{\delta}$. Also the first-order
change of exit probabilities in \eqref{exit} matters when
comparing second-order costs. Thus the comparison leading to
the sign criterion (2.62) does not give a counterexample.

\paragraph{A bound valid for every continuation.}
For $l>a$, the initial slack for the alternative is explicit.
In \eqref{collapse} take $h=1$, $B=2a$ and $c=a$. Integrating
the derivative from $a$ to $l$ and normalizing gives
\[
           1-g_2(\pi)=\frac{3(l-a)}{4(l+2a)} .
\]
During the initial experiment the slack differs from this by
$o(1)$ uniformly, by continuity. For every continuation reaching
the same confidence $b$, \eqref{defect} therefore gives
\[
 \E\tau_b-\E_{\rm FTL}\tau_b
   \ \ge\ \left(\frac{3(l-a)}{4(l+2a)}+o(1)\right)
                 \frac{\delta\delta^*}{\mu^2 a^2}.
\]
At $l=a$ the initial slack vanishes but the comparison is still
strict for a fixed positive step. With positive probability
the observed weight moves strictly below $a$ before exit, and
by continuity spends positive time below it. The running
correction is then strictly positive in expectation. This
addresses the alternative directly without approximating its
continuation value.

\section{Implementation by switching with a tolerance}

The prescription at simultaneous ties need not be implemented
by a strong solution of a discontinuous feedback equation. We
show explicitly that a policy with locally finite switching
approaches the same bound. At each switch choose a current leader
and observe it until either the search finishes or its log weight
falls $\eta>0$ below the largest other log weight. In the latter
case switch again. Each completed observation period requires
a drop of at least $\eta$. The driving observation and the
deterministic drift are uniformly continuous on every compact
time interval, excluding accumulation of switching times there.

At all times the range of the nonleading log weights is at most
$\eta$. To verify the induction, at the beginning of a period
the unobserved values lie in $[c-\eta,c]$, where $c$ is their
maximum. If the observed weight is above $c$ the assertion holds.
If it drops below $c$ it remains at least $c-\eta$ up to the
switch, when the new unobserved interval again has range at most
$\eta$. At ties any one maximum can be excluded. The played
coordinate always lies within $\eta$ of the maximum in log scale.

Before reaching $b$, these vectors for $\eta\le1$ stay in a
compact subset of the positive simplex, since the nonleaders
sum to at least $1-b$ and their ratio is at most $e$. On that
compact set, continuity of $F$ and $g$ and their equality
conditions imply uniformly as $\eta\downarrow0$
\[
  F(P_t)\le\psi(b)+o(1),\qquad g_{J_t}(P_t)\ge1-o(1).
\]
The stopped drift identity at $\tau_b\wedge t$ therefore yields
\[
  \E(\tau_b\wedge t)\le
   \frac{2[\psi(b)-\psi(a)+o(1)]}{\mu^2(1-o(1))}.
\]
Taking $t\to\infty$ and then $\eta\downarrow0$ proves the
infimum claim even for this class of simple switching rules.

\section{Scope}

The proof uses the equal drift magnitudes and the ability to
observe exactly one cell at a time. For a general prior the
initial correction $F(\pi)-\psi(M_0)$ can be positive. Equation
\eqref{defect} then leaves a tradeoff between the terminal and
running corrections. Determining that tradeoff for arbitrary
priors remains a distinct problem.

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}